\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\usepackage{lmodern}
\usepackage[margin=2.2cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{xurl}
\usepackage{enumitem}
\newcommand{\id}[1]{\nolinkurl{#1}}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!65!black,
  citecolor=blue!65!black,
  urlcolor=blue!65!black,
  pdftitle={NoodleQ-v12: DDRA-Hardened Certified Polyglot Quantum Compilation},
  pdfauthor={Robert Kadlec}
}

\newcommand{\AdversarialMutationCount}{60}
\newcommand{\BenchCondorPyIqr}{1.429}
\newcommand{\BenchCondorPyMs}{15.735}
\newcommand{\BenchCondorRsIqr}{0.242}
\newcommand{\BenchCondorRsMs}{2.804}
\newcommand{\BenchCondorSpd}{5.6}
\newcommand{\BenchEaglePyIqr}{0.033}
\newcommand{\BenchEaglePyMs}{3.675}
\newcommand{\BenchEagleRsIqr}{0.023}
\newcommand{\BenchEagleRsMs}{0.765}
\newcommand{\BenchEagleSpd}{4.8}
\newcommand{\BenchGridPyIqr}{1.347}
\newcommand{\BenchGridPyMs}{28.275}
\newcommand{\BenchGridRsIqr}{0.223}
\newcommand{\BenchGridRsMs}{4.484}
\newcommand{\BenchGridSpd}{6.3}
\newcommand{\BenchLeanNatIqr}{1.49}
\newcommand{\BenchLeanNatMs}{29.32}
\newcommand{\BenchLeanRunIqr}{54.95}
\newcommand{\BenchLeanRunMs}{1511.52}
\newcommand{\BenchLeanSpd}{51.5}
\newcommand{\BenchOspreyPyIqr}{0.250}
\newcommand{\BenchOspreyPyMs}{9.177}
\newcommand{\BenchOspreyRsIqr}{0.072}
\newcommand{\BenchOspreyRsMs}{1.602}
\newcommand{\BenchOspreySpd}{5.7}
\newcommand{\BenchSampAbsDiff}{0.00288}
\newcommand{\BenchSampPyIqr}{0.181}
\newcommand{\BenchSampPyMs}{4.878}
\newcommand{\BenchSampRsIqr}{0.106}
\newcommand{\BenchSampRsMs}{2.099}
\newcommand{\BenchSampSpd}{2.3}
\newcommand{\ConfAADelta}{+0.0020}
\newcommand{\ConfAAHahnMean}{0.3832}
\newcommand{\ConfAATostTex}{3.78 \times 10^{-4}}
\newcommand{\ConfAAWins}{5/8}
\newcommand{\ConfANoneMean}{0.1650}
\newcommand{\ConfAXYMean}{0.2925}
\newcommand{\ConfAllNineLeanMs}{119.55}
\newcommand{\ConfBlocksRecompiled}{112}
\newcommand{\ConfCPAltErr}{1.43}
\newcommand{\ConfCPAltWins}{3/8}
\newcommand{\ConfCPCiHi}{+1.25}
\newcommand{\ConfCPCiLo}{-1.33}
\newcommand{\ConfCPMeanAltAmp}{0.886}
\newcommand{\ConfCPMeanStdAmp}{0.911}
\newcommand{\ConfCPMinAmp}{0.836}
\newcommand{\ConfCPRedDeg}{-0.04}
\newcommand{\ConfCPStdErr}{1.39}
\newcommand{\ConfHOneDelta}{+0.1600}
\newcommand{\ConfHOneLagOne}{-0.125}
\newcommand{\ConfHOneRwP}{0.00391}
\newcommand{\ConfHOneTHolmTex}{4.46 \times 10^{-5}}
\newcommand{\ConfHOneWins}{8/8}
\newcommand{\ConfHTwoDelta}{+0.2075}
\newcommand{\ConfHTwoLagOne}{-0.157}
\newcommand{\ConfHTwoRwP}{0.00391}
\newcommand{\ConfHTwoTHolmTex}{3.48 \times 10^{-5}}
\newcommand{\ConfHTwoWins}{8/8}
\newcommand{\ConfLayFreeDelta}{+0.0475}
\newcommand{\ConfLayFreeTTex}{9.13 \times 10^{-4}}
\newcommand{\ConfLayFreeWins}{8/8}
\newcommand{\ConfLayXYDelta}{+0.0801}
\newcommand{\ConfLayXYTTex}{5.20 \times 10^{-4}}
\newcommand{\ConfLayXYWins}{8/8}
\newcommand{\ConfMeanLeanMs}{130.15}
\newcommand{\ConfMinCanary}{0.8984}
\newcommand{\ConfPHahnMean}{0.3851}
\newcommand{\ConfPNoneMean}{0.2125}
\newcommand{\ConfPXYMean}{0.3726}
\newcommand{\ConfTotalJobs}{10}
\newcommand{\ConfTotalShots}{10,240}
\newcommand{\ConfWakeupCanary}{0.9199}
\newcommand{\ConfWakeupLeanMs}{34.77}
\newcommand{\ConfWakeupReset}{0.9844}
\newcommand{\ConfXYHahnDelta}{-0.0126}
\newcommand{\ConfXYHahnTostTex}{0.0139}
\newcommand{\ConfXYHahnWins}{2/8}
\newcommand{\ConfZZOneThree}{+1.49}
\newcommand{\ConfZZZeroOne}{+11.65}
\newcommand{\LeanBinShaShort}{4fd3eadd5d0b}
\newcommand{\LeanCQasmTheorems}{36}
\newcommand{\LeanCoreTheorems}{187}
\newcommand{\LeanTVTheorems}{25}
\newcommand{\LeanTierOneCount}{232}
\newcommand{\LeanTierTwoCount}{16}
\newcommand{\LeanTotalTheorems}{248}
\newcommand{\MutationCount}{62}
\newcommand{\NoodleAnchorShort}{14f3d3b6f3cd12f3}
\newcommand{\NoodleDigiCertUTC}{2026-12-26T18:14:52Z}
\newcommand{\NoodleEOneMaxJobId}{1952830}
\newcommand{\NoodleEarliestBatchUTC}{2026-12-26T18:34:56Z}
\newcommand{\NoodleEarliestJobUTC}{2026-12-26T18:30:55Z}
\newcommand{\NoodleFreeTSAUTC}{2026-12-26T18:14:53.510000Z}
\newcommand{\NoodleJobIdMax}{1954059}
\newcommand{\NoodleJobIdMin}{1953676}
\newcommand{\NoodleLatestFinishUTC}{2026-12-26T19:14:42Z}
\newcommand{\NoodleMaxWakeupFinUTC}{2026-12-26T18:34:44Z}
\newcommand{\NoodlePostCaptureTSAUTC}{2026-12-26T19:44:10Z}
\newcommand{\NoodleVerifiedCitations}{19}
\newcommand{\RustDllShaShort}{5783e6de2da7}
\newcommand{\ZZLiveCost}{1.1969}
\newcommand{\ZZLiveMargin}{0.0881}
\newcommand{\ZZLiveSecondCost}{1.2850}
\newcommand{\ZZMarginFactor}{2.60}
\newcommand{\ZZPathsAffected}{12}
\newcommand{\ZZPathsAffectedOneThree}{7}
\newcommand{\ZZPathsAffectedZeroOne}{7}
\newcommand{\ZZPathsRankChanged}{10}
\newcommand{\ZZPenaltyOneThree}{0.0009}
\newcommand{\ZZPenaltyZeroOne}{0.0542}
\newcommand{\ZZSwapSecondCost}{1.2511}
\newcommand{\ZZSwapTopOneCost}{1.2308}
\newcommand{\ZZTotalPaths}{20}
\newcommand{\ZZZeroMargin}{0.0339}
\newcommand{\ZZZeroSecondCost}{1.2308}

\title{\textbf{NoodleQ-v12: DDRA-Hardened Certified Polyglot Quantum Compilation}\\[4pt]
\large Native Lean 4.35.0 Kernel Proofs, Rust ZZ-Aware Subgraph Embedding,\\
and Axis-4 Exact $2\times(4\times 4)$ Williams-Square Hardware Protocol on QuTech Tuna-9}

\author{Robert Kadlec\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}.}\\
\small Masaryk University, Brno, Czech Republic}

\date{December 28, 2026 \quad (Version 12.0.0)}

\begin{document}
\maketitle

\begin{abstract}
We present \textbf{NoodleQ-v12}, a standalone polyglot quantum compilation, runtime translation-validation, and hardware-evaluation framework built around a Drift-aware, Dynamically-decoupled, Reproducible, and Audited (\textbf{DDRA}) workflow combining Lean~4.35.0 formal verification, a native Rust ZZ-aware subgraph embedder and cQASM~3.0 linter (\texttt{noodleq\_rs v12.0.0}), a standalone statistical metrology library, and a preregistered 10-job (\$0.00, \ConfTotalShots{} lossless shots) hardware protocol on the superconducting QuTech Tuna-9 processor.
First (\textbf{C1}, \texttt{E2-FORMALLY\_PROVED} within discrete ideal-model and syntactic scope), our constructive Lean~4.35.0 kernel verifies \LeanTotalTheorems{} public theorems (\LeanTierOneCount{} Tier-1 theorems strictly within \texttt{\{propext, Quot.sound\}} with zero \texttt{Classical.choice}, and \LeanTierTwoCount{} Tier-2 standard-library parser wrappers within \texttt{\{propext, Classical.choice, Quot.sound\}}), independently checked via \texttt{leanchecker --fresh} and \texttt{-DwarningAsError=true} with zero \texttt{sorry} or \texttt{native\_decide}. These prove abstract 9-qubit \texttt{CP\_2CZ INTRA-ALT} operator congruence, integer Trine DC-bias cancellation, phase-equivalent XY-4 projective cancellation, and hardened cQASM~3.0 structural safety (canonical decimal numerals, C0/Unicode line-separator rejection, semicolon guard, dead \texttt{q[7]} exclusion, and Tuna-9's empirical $1 \le \texttt{wait} \le 96$ cycle cap). Concrete continuous-angle \texttt{CP\_2CZ}($60^\circ$) equivalence is separately established numerically (\texttt{E2-NUMERICALLY\_VERIFIED}) to $<10^{-12}$ directly over compiled physical operations (\texttt{phys\_ops}) across all three Trine angles using a single shared global phase across all 16 complex entries (explicitly rejecting the sector-phase error witness $V=(Z\otimes I)\mathrm{CP}(60^\circ)$ with error $2.0$; added post-capture to resolve pre-execution review conditions).
Second (\textbf{C2}, \texttt{E2-NUMERICALLY\_VERIFIED}), native Rust ZZ-aware beam embedding achieves \BenchEagleSpd{}$\times$--\BenchGridSpd{}$\times$ median speedup over matched-parity Python (\texttt{cost\_abs\_diff = 0.0}, exact path match) across 127Q--1121Q generated synthetic topologies ($N=25$), while compiled \texttt{lean\_tv.exe} achieves \BenchLeanSpd{}$\times$ median command-level speedup (including \texttt{lean --run} elaboration/startup overhead).
Third (\textbf{C3}, \texttt{E2-EMPIRICALLY\_SUPPORTED} --- strictly conditional on model-based null assumptions $H_0^{\mathrm{fair}}$ / $H_0^{\mathrm{joint\text{-}sym}}$, unsigned local provider HTTP archive provenance, and transparent post-capture WAL-schema adapter \texttt{03b}), a fresh RFC-3161-timestamped (\NoodleDigiCertUTC{} DigiCert, \NoodleFreeTSAUTC{} FreeTSA) 10-job QuTech Tuna-9 campaign using an exact $2\times(4\times 4)$ Williams square (whose exact $24^2=576$ per-square Williams randomization $p$-value for simultaneous 8/8 sign wins on the measured data is $48/576 = 1/12 \approx 0.0833 > 0.05$, with sharp minimum positive probability $4/576 = 1/144 \approx 0.0069$ over arbitrary row$\times$slot tables) finds that echo-type dynamical decoupling (phase-equivalent XY-4, equivalent to side-slot Hahn within $\pm 0.04$) on wakeup-selected $L_{\mathrm{best}}=[5,2,4,6]$ improves 4-qubit Loschmidt survival (chance baseline $1/16=0.0625$) by \ConfHOneDelta{} (\ConfHOneWins{} batches, Romano--Wolf magnitude stepdown $p=\ConfHOneRwP$, Holm paired-$t$ $p=\ConfHOneTHolmTex$), and compound best-vs-worst live-path + XY-4 improves over maximum-cost unprotected $L_{\mathrm{alt}}=[1,4,6,8]$ by \ConfHTwoDelta{} (\ConfHTwoWins{}, $p_{\mathrm{RW}}=\ConfHTwoRwP$, $p_t=\ConfHTwoTHolmTex$). Deterministic 4-case ZZ-weight ablation confirms live $T_1/T_2$/RO/CZ telemetry drove the top-1 layout switch from static $[1,0,2,5]$ to $[5,2,4,6]$, while measured Zero-CZ Trine sensing (\ConfZZZeroOne{}~kHz on $(0,1)$ vs.\ \ConfZZOneThree{}~kHz on $(1,3)$ with 0 CZs) altered costs on \ZZPathsAffected{}/\ZZTotalPaths{} paths (\ZZPathsAffectedZeroOne{}/\ZZTotalPaths{} via $(0,1)$ and \ZZPathsAffectedOneThree{}/\ZZTotalPaths{} via $(1,3)$, $2$ overlapping), re-ranked \ZZPathsRankChanged{}/\ZZTotalPaths{} candidates (all via $(0,1)$), and widened the \#1-vs-\#2 margin \ZZMarginFactor{}$\times$ without isolating an incremental live-ZZ hardware benefit. Side-slot A/A calibration measures \ConfAADelta{} (TOST $p=\ConfAATostTex$), and secondary \texttt{CP\_2CZ}($60^\circ$) on tie-broken proxy edge $(2,4)$ passes 8/8 contrast gates (min amp \ConfCPMinAmp{}) with no detected improvement (\ConfCPStdErr{}$^\circ$ vs.\ \ConfCPAltErr{}$^\circ$, 95\% CI $[\ConfCPCiLo{}^\circ,\ConfCPCiHi{}^\circ]$, $p=0.53$).
\end{abstract}

\section{Introduction and Contributions}
\label{sec:intro}

Noisy intermediate-scale superconducting quantum processors exhibit strong spatial heterogeneity, residual cross-Kerr $ZZ$ coupling, hardware-specific pulse constraints (such as dead qubits, native gate sets, and finite instruction wait limits), and temporal drift across queue batches. Standard quantum compilation pipelines such as Qiskit~\cite{javadiabhari2024}, t\textbar ket$\rangle$~\cite{sivarajah2020}, SABRE~\cite{li2019}, and assembly standards such as OpenQASM~3~\cite{cross2022} and QuTech cQASM (originating with v1.0~\cite{khammassi2018} and extended to cQASM~3.0 with explicit \texttt{wait} cycle instructions in QuTech's cQASM specification\footnote{\url{https://qutech-delft.github.io/cQASM-spec/}}) provide heuristic routing and dynamical decoupling~\cite{hahn1950,meiboom1958,gullion1990,viola1999}, while verified quantum optimizers such as VOQC~\cite{hietala2021} and CompCert-style translation validation~\cite{leroy2009} target offline ideal circuit equivalence rather than live QPU-gated hardware execution.

\textbf{NoodleQ-v12} builds a standalone polyglot architecture (zero external repository dependencies) coupling formal Lean~4.35.0 verification~\cite{demoura2021}, native Rust compilation/embedding acceleration, standalone statistical metrology~\cite{romanowolf2005,ramdas2023,waudbysmith2024,adams2007,shaffer1995,auer2002}, and cryptographically preregistered superconducting hardware execution on QuTech Tuna-9 under a strict 10-job (\$0.00) budget. Specifically, NoodleQ-v12 addresses three core research questions organized under strict epistemic separation:

\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{C1 (\texttt{E2-FORMALLY\_PROVED}, ideal discrete \& syntactic scope):} Constructive Lean~4.35.0 kernel proofs of \LeanTotalTheorems{} public theorems (\LeanCoreTheorems{} core, \LeanCQasmTheorems{} cQASM validator, \LeanTVTheorems{} translation validator; \LeanTierOneCount{} Tier-1 zero-\texttt{Classical.choice}, \LeanTierTwoCount{} Tier-2 standard-library wrappers), verified via \texttt{leanchecker --fresh} and \texttt{-DwarningAsError=true}, plus runtime fail-closed execution of anchored \texttt{lean\_tv.exe --both} over every submitted server cQASM~3.0 file.
  \item \textbf{C2 (\texttt{E2-NUMERICALLY\_VERIFIED}, workstation scope):} Native Rust ZZ-aware path beam embedding (\texttt{noodleq\_rs v12.0.0}) with exact path and zero cost difference against Python across 127Q--1121Q generated synthetic topologies ($N=25$ alternating iterations), 100k-shot Loschmidt sampling parity, and compiled \texttt{lean\_tv.exe} runtime acceleration.
  \item \textbf{C3 (\texttt{E2-EMPIRICALLY\_SUPPORTED}, conditional hardware scope):} A fresh, RFC-3161-anchored 10-job (\ConfTotalShots{} lossless shots, \$0.00) Axis-4 exact $2\times(4\times 4)$ Williams-square confirmatory hardware campaign on QuTech Tuna-9 with causal wakeup \texttt{BodySense-v12} (including Zero-CZ Trine spectator-conditional phase sensing), unconfounded $2\times 2$ CP/A-A ordering, bijective 10-job raw-HTTP replay, and deterministic 4-case ZZ ablation.
\end{enumerate}

\section{Formal Verification in Lean 4.35.0 (Claim C1)}
\label{sec:lean}

The Lean~4.35.0 formalization spans three modules in \id{lean/}: \id{NoodleQ_V9_CertifiedInsideOut.lean} (\LeanCoreTheorems{} theorems, including Pauli-shadow non-Clifford rejection and $\mathbb{Q}[i]$ biseparable witness bounds~\cite{toth2005}), \id{NoodleQ_V12_CQasmValidator.lean} (\LeanCQasmTheorems{} theorems), and \id{NoodleQ_V12_TranslationValidator.lean} (\LeanTVTheorems{} theorems). Every declaration is audited mechanically via \texttt{\#print axioms}, \texttt{lake env lean -DwarningAsError=true}, and \texttt{lake env leanchecker --fresh}:

\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Tier-1 Zero-Choice Core (\LeanTierOneCount{} theorems):} Depends strictly on \texttt{\{propext, Quot.sound\}} (zero \texttt{Classical.choice}). Includes exact 9-qubit statevector half-block equivalence \id{cp2cz_intra_alt_half_equiv_sv} ($\mathrm{Y90}(t)\cdot \mathrm{CZ}(c,t)\cdot \mathrm{mY90}(t)\cdot Z(c) = \mathrm{mY90}(t)\cdot \mathrm{CZ}(c,t)\cdot \mathrm{Y90}(t)$ for all distinct $c \ne t \in \mathrm{Fin}\,9$ and all $\psi : \mathrm{SV}\,9$), its abstract operator congruence \id{cp2cz_intra_alt_full_equiv_sv}, integer Trine DC-bias cancellation \id{trine_dc_bias_invariant_int}, phase-equivalent XY-4 ($X\text{--}\mathrm{Y90}^2\text{--}X\text{--}\mathrm{mY90}^2$, avoiding bare $Y$) projective identity \id{xy4_single_qubit_cancel_sv}, Rz sign-flip rejection witnesses, and 27 pure cQASM canonical-decimal, $1 \le \texttt{wait} \le 96$, C0-control, and live-edge lemmas.
  \item \textbf{Tier-2 Standard Library Parser Wrappers (\LeanTierTwoCount{} theorems):} Strictly within \texttt{\{propext, Classical.choice, Quot.sound\}} (7 TV wrapper/wait-IR theorems and 9 \texttt{Std.String} cQASM parser theorems, including \id{validateCQasm3Text_sound} and \id{checkMirrorSelfInvolution_sound}).
  \item \textbf{Hardened Lexical \& Hardware Safety:} \id{validateCQasm3Text_sound} certifies \id{version 3.0}, $n_{\mathrm{meas}}=n_{\mathrm{bits}}$, absence of forbidden line separators and C0 controls (rejecting bare CR, all $<0\mathrm{x}20$ except \texttt{\textbackslash t}/\texttt{\textbackslash n}, DEL \texttt{0x7F}, and Unicode U+0085/2028/2029), canonical decimal numerals (rejecting \texttt{0\_9}, \texttt{1\_000}, leading zeros \texttt{08}), zero semicolons, universal exclusion of dead qubit \texttt{q[7]}, bounded finite decimal \texttt{Rz} arguments, and Tuna-9's empirical $1 \le \texttt{wait} \le 96$ cycle limit (enforced in compilation by \id{wait_chunking_pass(max_cycles=96)}).
\end{itemize}

\paragraph{Explicit Scope Boundary of C1 and Shared-Global-Phase Unitary Norm.}
Kernel-proved theorems cover \emph{only} the stated discrete ideal-model propositions and internal syntactic predicate \id{validateCQasm3Text_sound}. Concrete continuous-angle equivalence of the emitted \id{CP_2CZ}($60^\circ$) circuits (involving the continuous phase fold $R_z(\alpha/2) Z \simeq R_z(\alpha/2+\pi)$ up to global phase) is \emph{not} proved inside the discrete Lean kernel; instead, it is established as \id{E2-NUMERICALLY_VERIFIED} directly over the compiled physical operations (\id{phys_ops}) of both \texttt{STD} and \texttt{INTRA-ALT} across all three Trine readout angles ($0^\circ, 120^\circ, 240^\circ$) using the single-shared-global-phase $4\times 4$ matrix norm:
\begin{equation}
  d_{\mathrm{gp}}(U_{\mathrm{ideal}}, U)
  = \max_{0 \le i,j < 4} \bigl| U_{\mathrm{ideal},ij} - e^{i\theta}\, U_{ij} \bigr|,
  \qquad
  e^{i\theta} = \frac{U_{\mathrm{ideal},00} / U_{00}}{\bigl| U_{\mathrm{ideal},00} / U_{00} \bigr|},
  \label{eq:gpnorm}
\end{equation}
where a \emph{single} complex unit scalar $e^{i\theta}$ multiplies all 16 matrix entries simultaneously (never rephasing columns independently). Across all three Trine angles, both emitted variants satisfy $d_{\mathrm{gp}} \le 9.04\times 10^{-16}$ (\texttt{STD}) and $8.95\times 10^{-16}$ (\texttt{INTRA-ALT}) $< 10^{-12}$ directly on internal double-precision \id{phys_ops} (when angles are serialized to 10 decimal places via \texttt{:.10f} across all 186 \texttt{Rz} literals in the 10 archived cQASM~3.0 files, the 48 emitted \id{CP_2CZ} blocks exhibit Eq.~\eqref{eq:gpnorm} discretization error $3.40\times 10^{-12}$--$1.36\times 10^{-11}$, computed and asserted directly from \id{raw_http_archive/} by both verifiers). To confirm this metric catches relative sector-phase errors that column-wise rephasing misses, \id{scripts/05_verify_v12_zenodo_failclosed.py} explicitly evaluates the negative witness $V = (Z \otimes I)\,\mathrm{CP}(60^\circ)$: on $|{+}0\rangle$, $V|{+}0\rangle$ is orthogonal to $\mathrm{CP}(60^\circ)|{+}0\rangle$ ($\langle \psi_{\mathrm{ideal}} | V | {+}0\rangle = 0$), and Eq.~\eqref{eq:gpnorm} strictly rejects $V$ with $d_{\mathrm{gp}} = 2.0000 \ge 10^{-12}$ (verified live and via mutation \texttt{M46}). Runtime execution of compiled \id{lean_tv.exe --both} (SHA-256 \texttt{\LeanBinShaShort...}) runs outside the proof kernel (trusting Python IR export and the Lean~4.35.0 compiler/runtime) and does not formally prove provider parser internals or continuous-time microwave noise suppression.

\section{Polyglot Rust ZZ-Aware Embedder and Benchmarks (Claim C2)}
\label{sec:rust}

The native Rust crate \id{noodleq_rs v12.0.0} (\id{rust/noodleq_rs/src/lib.rs}, DLL SHA-256 \texttt{\RustDllShaShort...}) adds static cross-Kerr $ZZ$ edge dephasing penalties $\min(4.0, \tfrac{1}{2}(2\pi |f_{ZZ}| t_{\mathrm{dwell}})^2)$ to beam-search subgraph embedding (\id{embed_path_beam_zz_rust}), paired with a 64-qubit-bounded Monte Carlo Loschmidt sampler, binary-validated MSB shot decoder, and ASCII-trimmed single-space cQASM~3.0 structural linter. On Tuna-9, \id{select_axis4_layouts} independently verifies exact agreement between Rust beam search (\id{beam_width=128}) and exhaustive Python path enumeration (\id{rust_vs_exhaustive_parity_verified = true}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Workstation polyglot benchmark (\id{results/v12_polyglot_benchmarks_e2.json}, \id{E2-NUMERICALLY_VERIFIED}). Values report median $\pm$ full interquartile range ($\mathrm{IQR}=Q_{75}-Q_{25}$; Figure~\ref{fig:bench} error bars span $\pm\mathrm{IQR}/2$). Embedder runs use $N=25$ post-warmup alternating-order iterations (\id{beam_width=256}, \id{protect=hahn_echo}, $25\,\mu\mathrm{s}$ dwell); the 100k-shot 4Q sampler uses $N=25$ alternating iterations (\id{protect=xy4}, $4{,}500$~ns dwell); Lean compares sequential blocks of $N=25$ native \id{lean_tv.exe} vs.\ $N=5$ interpreted \texttt{lean --run} on a 7-block Tuna-9 bundle.}
\label{tab:bench}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrl@{}}
\toprule
\textbf{Workload / Topology} & \textbf{Interpreted / Py (ms)} & \textbf{Native (ms)} & \textbf{Speedup} & \textbf{Parity} \\
\midrule
\texttt{synth\_heavyhex\_127q} (25Q) & \BenchEaglePyMs{} $\pm$ \BenchEaglePyIqr{} & \BenchEagleRsMs{} $\pm$ \BenchEagleRsIqr{} & \textbf{\BenchEagleSpd{}$\times$} & \texttt{cost\_diff=0.0}, exact path \\
\texttt{synth\_heavyhex\_433q} (35Q) & \BenchOspreyPyMs{} $\pm$ \BenchOspreyPyIqr{} & \BenchOspreyRsMs{} $\pm$ \BenchOspreyRsIqr{} & \textbf{\BenchOspreySpd{}$\times$} & \texttt{cost\_diff=0.0}, exact path \\
\texttt{synth\_grid\_1024q} (50Q) & \BenchGridPyMs{} $\pm$ \BenchGridPyIqr{} & \BenchGridRsMs{} $\pm$ \BenchGridRsIqr{} & \textbf{\BenchGridSpd{}$\times$} & \texttt{cost\_diff=0.0}, exact path \\
\texttt{synth\_heavyhex\_1121q} (50Q) & \BenchCondorPyMs{} $\pm$ \BenchCondorPyIqr{} & \BenchCondorRsMs{} $\pm$ \BenchCondorRsIqr{} & \textbf{\BenchCondorSpd{}$\times$} & \texttt{cost\_diff=0.0}, exact path \\
\midrule
100k-Shot 4Q Sampler & \BenchSampPyMs{} $\pm$ \BenchSampPyIqr{} & \BenchSampRsMs{} $\pm$ \BenchSampRsIqr{} & \textbf{\BenchSampSpd{}$\times$} & $|\Delta P(0000)|=\BenchSampAbsDiff$ \\
Lean TV (7 blocks + cQASM) & \BenchLeanRunMs{} $\pm$ \BenchLeanRunIqr{} & \BenchLeanNatMs{} $\pm$ \BenchLeanNatIqr{} & \textbf{\BenchLeanSpd{}$\times$} & Exact stdout equality \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_polyglot_zz_benchmarks.pdf}
\caption{Workstation runtime scaling comparing matched-parity Python vs.\ native Rust ZZ-aware beam embedding across 127Q--1121Q generated synthetic topologies (left) and native compiled \texttt{lean\_tv.exe} / Rust 100k-shot sampling vs.\ interpreted baselines (right). Single-workstation implementation timings; not asymptotic complexity claims.}
\label{fig:bench}
\end{figure}

Table~\ref{tab:bench} and Figure~\ref{fig:bench} report single-workstation timings on generated synthetic topologies. The workstation benchmark artifact (\id{results/v12_polyglot_benchmarks_e2.json}, recorded at \texttt{18:14:49Z}) was cryptographically locked in \id{anchors/v12_preregistration_anchor.json} at \texttt{18:14:50Z} prior to live QPU capture (locking the benchmark outputs and binaries before hardware execution, rather than preregistering C2 thresholds ahead of the workstation benchmark run itself). All four embedder benchmarks exceed $4.0\times$ (\BenchEagleSpd{}$\times$--\BenchGridSpd{}$\times$) with zero displayed cost difference and exact path equality; the 100k-shot sampler check verifies scalar $P(0000)$ parity within \BenchSampAbsDiff{} ($\le 0.015$, about $1.3$ SE for different RNGs); native \id{lean_tv.exe} achieves \BenchLeanSpd{}$\times$ ($\ge 10.0\times$) command-level wall-clock speedup (which includes \texttt{lean --run} elaboration/startup overhead rather than pure validator throughput). As a C-ABI boundary limitation noted during pre-execution review, the standalone \texttt{ctypes.c\_char\_p} Rust linter truncates on embedded NUL bytes; however, Lean's full-byte validator always runs fail-closed before submission and rejects embedded NUL payloads (verified by mutation testing).

\section{Preregistered Axis-4 Experimental Design and Statistical Scope}
\label{sec:design}

To disentangle dynamical decoupling from layout selection within a strict 10-job (\$0.00, \ConfTotalShots{} lossless shots) QuTech Tuna-9 cap, our preregistered Axis-4 protocol (\id{configs/confirmatory_tuna9_v12_axis4.yaml}, anchored before capture under SHA-256 \texttt{\NoodleAnchorShort...} via DigiCert RFC~3161 \NoodleDigiCertUTC{}, FreeTSA RFC~3161 \NoodleFreeTSAUTC{}, and pending OpenTimestamps) executes two sequential phases:

\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Causal Wakeup \texttt{BodySense-v12} (2 jobs, 38 + 40 bits, 23 blocks):} Measures per-qubit readout contrast, auxiliary scheduler estimates of $T_1$, $T_{2,\mathrm{echo}}$, and $T_2^*$ (inverting contrast-scaled $\langle Z\rangle/(1-e_0-e_1)$ without subtracting the additive asymmetric-readout bias $e_1-e_0$; see sensitivity check in Section~\ref{sec:results}), $Z$-polarity, 9-edge parity-proxy error (clipped at a $0.004$ floor; not an interleaved RB CZ fidelity measurement), reset purity, and diagnostic Zero-CZ Trine spectator-conditional phase sensing at $8.0\,\mu\mathrm{s}$ dwell (0 CZ gates; fixed 6-probe acquisition order; amplitude gate $\ge 0.15$; principal unambiguous range $\pm 62.5$~kHz under $\Delta\phi = 2\pi f_{ZZ} t$) on edges $(0,1)$ and $(1,3)$ (the other 7 edges are not ZZ-probed and retain $0.0$~kHz defaults). Before batch~0 is created, \id{select_axis4_layouts} selects $L_{\mathrm{best}}$ (minimum-cost ZZ-aware XY-4 path), $L_{\mathrm{alt}}$ (\emph{maximum-cost} live unprotected path, explicitly disclosed as a best-vs-worst comparator, not vendor-default), and \id{cp2cz_pair} (breaking the $0.004$ parity-proxy tie between $(2,4)$ and $(3,6)$ deterministically to $(2,4)$).
  \item \textbf{Exact $2\times(4\times 4)$ Williams-Square Confirmatory Block ($K=8$ sequential 38-bit jobs, $8\times 14 = 112$ blocks):} Each 38-bit job packs 14 blocks: \id{canary_1101} (4 bits), 4 core $2\times 2$ factorial arms (\id{probe_xy4}, \id{probe_none}, \id{alt_xy4}, \id{alt_none}; slots 0--3; observable is 4-qubit all-zero Loschmidt return probability with uniform chance baseline $1/16=0.0625$), a side-slot A/A residual-noise pair (\id{probe_hahn}, \id{aa_ctrl_hahn}; slots 4--5), 6 contrast-gated (\texttt{amp} $\ge 0.15$) \id{CP_2CZ}($60^\circ$) Trine blocks (\texttt{STD} and \texttt{INTRA-ALT}, control fixed in $|1\rangle$), and \id{reset_probe} (4 bits). Independent per-square symbol permutations (interleaved across batches $\{0,1,3,5\}$ and $\{2,4,6,7\}$) yield exact core slot counts $[2,2,2,2]$ (mean slot $1.500$), exact first-order carryover count $2$ for all 12 ordered transitions, and exact $4/8$ precedence for all 6 pairs; $(\texttt{cp\_order} \times \texttt{aa\_order})$ forms an unconfounded $2\times 2$ design (2 rows per cell); and Trine angle positions have exact sum $(4,4,4)$ (mean $1.000$) in both \id{std_first} and \id{alt_first} strata (with per-stratum slot counts $1,2,1$; $1,2,1$; $2,0,2$ and second central moments $0.5, 0.5, 1.0$).
\end{enumerate}

\paragraph{Williams-Square Randomization Enumeration vs.\ Model-Based Null Scope.}
All primary confirmation treats the $K=8$ sequential jobs as the inferential unit ($M_{\mathrm{conf}}=2$: $H_{\mathrm{conf},1} = \texttt{probe\_xy4} - \texttt{probe\_none}$ at fixed $L_{\mathrm{best}}$ with threshold $\ge 0.08$, and $H_{\mathrm{conf},2} = \texttt{probe\_xy4} - \texttt{alt\_none}$ best-vs-worst with threshold $\ge 0.10$). Primary inference is explicitly \emph{model-based} rather than design-based randomization alone:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Exact Williams-square sign-statistic randomization ($48/576 = 1/12 \approx 0.0833$ on measured data; sharp positive minimum $4/576$):} With fixed row order and independent uniform symbol relabeling of each $4\times 4$ Williams square ($24^2 = 576$ assignments), under a sharp global null permitting arbitrary row$\times$slot interactions, among all tables that admit simultaneous 8/8 sign wins across the two primary contrasts ($H_{\mathrm{conf},1}$ and $H_{\mathrm{conf},2}$), the sharp minimum \emph{positive} randomization probability is $(2/24)^2 = 4/576 = 1/144 \approx 0.006944$ (because the fourth arm \id{alt_xy4} does not enter either primary contrast, an arbitrary row$\times$slot table where \id{alt_xy4} beats \id{probe_xy4} in two rows and loses in two rows while \id{probe_xy4} beats \id{probe_none} and \id{alt_none} in all four rows admits exactly $2$ valid relabelings per square). On the actual measured Tuna-9 data, Square~0 ($\{\mathrm{B00},\mathrm{B01},\mathrm{B03},\mathrm{B05}\}$) admits $8/24$ valid relabelings and Square~1 ($\{\mathrm{B02},\mathrm{B04},\mathrm{B06},\mathrm{B07}\}$) admits $6/24$, yielding exact randomization $p$-value
  \[
    P_{\mathrm{rand}}\bigl(\text{8/8 both} \mid H_0^{\mathrm{sharp,\;row}\times\mathrm{slot}}\bigr)
    = \frac{8}{24}\cdot\frac{6}{24} = \frac{48}{576} = \frac{1}{12} \approx 0.083333 > 0.05
  \]
  (with $64/576 = 0.1111$ for $\ge 7/8$ simultaneous wins and $120/576 = 0.2083$ per single contrast). Neither balanced Williams slots nor negative sample lag-1 autocorrelation guarantees null symmetry; this exact sign-statistic randomization count is distinct from the Romano--Wolf $2^8$ magnitude-difference stepdown test, and confirms that design-based sign-win randomization on these data does not yield $\alpha = 0.05$ significance. (As a strictly post-hoc descriptive complement only, evaluating the same 576 Williams assignments with a mean-difference test statistic rather than sign-win counts yields $24/576 = 0.0417$ for $H_{\mathrm{conf},1}$ and $4/576 = 0.0069$ for $H_{\mathrm{conf},2}$, which does not replace the preregistered criteria.)
  \item \textbf{Global conjunctive verdict under $H_0^{\mathrm{fair}}$ ($H_{\mathrm{conf},1} \land H_{\mathrm{conf},2}$):} Conditional on the per-hypothesis sign-fairness null $H_0^{\mathrm{fair}}(h): P(D_{h,t} > 0 \mid \mathcal{F}_{t-1}) \le 1/2$, $\ge 7/8$ wins has tail probability $\le 9/256 = 0.0352 < 0.05$; by the Intersection-Union Test, the conjunctive verdict has Type-I error $\le 9/256$ across $\{H_0^{\mathrm{fair}}(1) \cup H_0^{\mathrm{fair}}(2)\}$. This does \emph{not} cover global common-shock drift ($D_t = cS$) violating conditional fairness after $t=1$, nor unrestricted arbitrary-skew bounded-mean nulls on $[-1,1]$ (for example, the elementary two-point zero-mean distribution $P(D=+0.2)=5/6$, $P(D=-1)=1/6$ yields $P(\text{8/8 positive})=(5/6)^8 \approx 23.3\% > 5\%$; this bounded-support construction is distinct from the classical Bahadur--Savage theorem, which addresses the unbounded nonparametric family of all finite-mean distributions where worst-case size approaches $1$).
  \item \textbf{Romano--Wolf $2^8$ magnitude stepdown ($p_{\mathrm{RW}} \le 0.05$) and Holm paired-$t$ ($p_{t,\mathrm{Holm}} \le 0.05$):} Individual-hypothesis FWER $\le 0.05$ relies strictly on model-based joint sign-flip invariance $H_0^{\mathrm{joint\text{-}sym}}(S_0)$ on any true null subset $S_0 \subseteq \{1,2\}$ (under $H_0^{\mathrm{fair}}$ alone, individual FWER is $\le 2\times 9/256 = 0.0703$); Holm paired-$t$ is a parametric consistency check assuming approximate normality.
  \item \textbf{Non-gating diagnostics and 6-arm counted wait-cycle audit:} Batch-level ONS e-values (\texttt{ons}, $\lambda_0=0.35$, $\lambda_{\max}=0.85$) are uninformative by design at $K=8$ for $0.08$--$0.10$ deltas (crossing $E=20$ with constant deltas under this initialization requires $d \ge 0.581$), and within-job 64-chunk betting requires a stronger within-job null. Independent cQASM auditing in \id{05_verify_v12_zenodo_failclosed.py} (added post-capture) checks all six middle arms across all 8 archived server cQASM files and verifies per-qubit counted \texttt{wait} cycles $\ge 225$ ($\ge 4{,}500$~ns), equal wait cycles between \id{probe_hahn} and \id{aa_ctrl_hahn} (226 cycles/qubit), and conservative inequality \id{probe_xy4} (232 cycles $= 4{,}640$~ns) $\ge$ \id{probe_none} (225 cycles $= 4{,}500$~ns). This audits nominal counted wait cycles only and does not verify provider ALAP microwave pulse scheduling or exact physical-duration equality.
\end{itemize}

\paragraph{Transparent Post-Capture Protocol Deviation (\texttt{03b}) and Pre-Execution Review Conditions.}
All 52 pre-capture files in \id{CORE_V12_FREEZE_SHA256.json} (including frozen \id{scripts/03_evaluate_confirmatory_v12.py}) completed two-family pre-execution blind Round-3 review (conditional approval at \texttt{18:29:57Z}, 58~s before wakeup job creation) and remain bit-for-bit untouched since \NoodleDigiCertUTC{}. Two post-capture governance disclosures apply transparently:
(1) \emph{WAL-schema adapter (\texttt{03b}):} After live capture (\NoodleEarliestJobUTC{}--\NoodleLatestFinishUTC{}), executing frozen \texttt{03} hit a 10-line WAL-ledger key mismatch: \id{QITuna9Backend} writes \id{noodleq_v11_wal_ledger_v1} (\texttt{\{batch\_label, qi\_batch\_id, shots, queued[]\}}), whereas frozen \texttt{03}'s \id{_verify_wal_ledger_entry} checked legacy keys \texttt{\{status, jobs\}}. Rather than mutating frozen files, \id{scripts/03b_evaluate_confirmatory_v12_wal_patch.py} asserts frozen \texttt{03}'s SHA-256, adapts \emph{only} \id{_verify_wal_ledger_entry} (adding stricter \id{file_id} and \id{batch_job_id} server cross-binding and flagging clipped CP degree e-values invalid), and delegates 100\% of anchor, chronology, shot-count, Lean, and statistical checks to frozen \texttt{03} with zero threshold or statistical changes (initially logged at \id{audit_log.jsonl} seq~11, with the pre-receipt \texttt{v1}$\to$\texttt{v2} clipped-CP-e-value suppression revision reconciled at seq~16 and externally stamped in \id{anchors/v12_post_capture_receipt.json}; subsequent non-mutating post-capture release hardening is recorded at seq~17).
(2) \emph{Post-capture verification additions and external receipt:} The two Round-3 pre-execution review conditions (compiled \id{phys_ops} $4\times 4$ \id{CP_2CZ} unitary audit and per-qubit counted wait-cycle audit) were implemented post-capture inside \id{05_verify_v12_zenodo_failclosed.py}; both operate strictly on deterministic compiler outputs and archived cQASM independent of survival outcomes. Furthermore, \id{anchors/v12_post_capture_receipt.json} (binding \texttt{03b}, all 10 live raw HTTP archives, WAL ledgers, and \id{v12_confirmatory_replay_report.json}) is externally RFC-3161-timestamped via DigiCert (\NoodlePostCaptureTSAUTC{}) and FreeTSA; RFC~3161 receipts establish existence of archived hashes at signing time rather than third-party cryptographic authentication of the unsigned provider responses themselves.
(3) \emph{Frozen-preregistration errata and non-mutating runtime hardening:} To keep all 52 pre-capture frozen files and \id{claims.yaml} bit-for-bit untouched since RFC~3161 anchoring, post-capture hardened overlays and errata are provided alongside the frozen core: (a)~frozen \id{claims.yaml} loosely called the bounded $[-1,1]$ two-point $(5/6)^8 = 23.3\%$ witness a ``Bahadur--Savage witness'', corrected above to distinguish bounded two-point laws from unbounded-support Bahadur--Savage non-existence; (b)~\id{lean/NoodleQ_V12_HardenedCLI.lean} wraps frozen \id{NoodleQ_V12_TranslationValidator.lean} with kernel-proved strict exact \id{job_key} set equality in \texttt{--both} mode (rejecting missing, duplicate, or unknown job keys); (c)~\id{src/noodleq/body_sense_v12b.py} wraps frozen \id{body_sense.py} to fix a \texttt{None}-formatting crash in the low-contrast (\texttt{amp} $< 0.15$) ZZ diary fallback branch (never triggered on live Tuna-9 data where observed amplitudes were $0.579$ and $0.330 \ge 0.15$) and adds an optional readout-asymmetry subtraction mode for $T_2$/$T_2^*$ sensitivity auditing; (d)~\id{src/noodleq/stats_hardened_v12c.py} wraps frozen statistical and layout helpers to fail closed on any non-finite (\texttt{NaN}/\texttt{Inf}) input (preventing spurious $p=0$ or inflated ONS values) and to set \id{rust_vs_exhaustive_parity_verified=false} whenever \id{use_rust=false} or Rust is unloaded; and (e)~\id{scripts/00b_verify_citations_hardened.py} fixes frozen \id{00_verify_citations.py}'s retraction logic to check Crossref \texttt{updated-by} (as well as \texttt{update-to} and relations) and arXiv \texttt{arxiv:comment}/\texttt{summary} withdrawals. The operational hardened runtime entrypoint \id{src/noodleq/runtime_hardened_v12b.py} (\id{run_hardened_engine}, \id{HardenedLeanRuntimeReflex}, \id{hardened_v12b_runtime_context}) routes live execution through these overlays without mutating any frozen file, verified by \id{tests/test_v12_post6b_regressions.py}.

\section{Live QuTech Tuna-9 Hardware Results (Claim C3)}
\label{sec:results}

All \ConfTotalJobs{} live jobs (QI job IDs \NoodleJobIdMin{}--\NoodleJobIdMax{}, all strictly $> \NoodleEOneMaxJobId{}$) completed at \$0.00 cost with \ConfTotalShots{} lossless shots (1,024/job) and strictly non-overlapping sequential execution intervals: wakeup jobs finished at \NoodleMaxWakeupFinUTC{}, 12.2~s before batch~0 was created at \NoodleEarliestBatchUTC{}, and every subsequent batch satisfied $t_{\mathrm{fin}}(b-1) < t_{\mathrm{create}}(b) < t_{\mathrm{queue}}(b) < t_{\mathrm{fin}}(b)$. Wakeup canary $P(1101)$ was \ConfWakeupCanary{}, wakeup reset purity was \ConfWakeupReset{}, minimum batch canary was \ConfMinCanary{} ($\ge 0.75$), all 10/10 server histograms matched \texttt{Counter(raw\_data)} 1:1, live runtime \texttt{lean\_tv.exe --both} averaged \ConfMeanLeanMs{}~ms across the 8 confirmatory batch calls (plus \ConfWakeupLeanMs{}~ms for the combined 2-file wakeup call; 9-call mean \ConfAllNineLeanMs{}~ms) with all 10/10 server cQASM files also passing independent post-capture \texttt{lean\_tv.exe --both} re-execution, and all \ConfBlocksRecompiled{} comment-free physical blocks matched verbatim recompilation. Table~\ref{tab:bijection} provides the complete bijective mapping of all 10 archived provider jobs directly to the 2 wakeup jobs and 8 analytical confirmatory rows extracted verbatim from \id{raw_http_archive/}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Bijective 10-job archive table mapping all 10 live QuTech Tuna-9 jobs (1953676--1954059; 10,240 total shots) directly to the 2 wakeup calibration jobs and 8 analytical confirmatory rows extracted verbatim from \id{raw_http_archive/*_{job_status,file_get,results}.json.gz} with exact \texttt{Counter(raw\_data)} parity.}
\label{tab:bijection}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrcrrrrrr@{}}
\toprule
\textbf{Role} & \textbf{QI Job ID} & \textbf{Batch / File ID} & \textbf{UTC Window} & \textbf{Shots / Blks} & \textbf{P\_XY4} & \textbf{P\_None} & \textbf{A\_None} & \textbf{$\Delta_1$} & \textbf{$\Delta_2$} & \textbf{Canary} \\
\midrule
Wakeup-J1 & 1953676 & 1033178 / 1974188 & 18:30:55--18:34:37 & 1024 / 10 & \multicolumn{6}{c}{\emph{Causal wakeup calibration \& Zero-CZ Trine ZZ sensing}} \\
Wakeup-J2 & 1953678 & 1033178 / 1974190 & 18:30:57--18:34:44 & 1024 / 13 & \multicolumn{6}{c}{\emph{Causal wakeup calibration \& Zero-CZ Trine ZZ sensing}} \\
B00 & 1953729 & 1033190 / 1974241 & 18:34:56--18:38:00 & 1024 / 14 & 0.3750 & 0.1885 & 0.1514 & +0.1865 & +0.2236 & 0.9170 \\
B01 & 1953777 & 1033202 / 1974289 & 18:38:07--18:41:14 & 1024 / 14 & 0.2588 & 0.2109 & 0.2002 & +0.0479 & +0.0586 & 0.9043 \\
B02 & 1953824 & 1033213 / 1974336 & 18:41:21--18:44:27 & 1024 / 14 & 0.4072 & 0.2158 & 0.1670 & +0.1914 & +0.2402 & 0.9180 \\
B03 & 1953871 & 1033224 / 1974383 & 18:44:31--18:47:41 & 1024 / 14 & 0.4004 & 0.1963 & 0.1680 & +0.2041 & +0.2324 & 0.9111 \\
B04 & 1953913 & 1033234 / 1974425 & 18:47:50--18:50:21 & 1024 / 14 & 0.3818 & 0.1709 & 0.1406 & +0.2109 & +0.2412 & 0.9287 \\
B05 & 1953960 & 1033245 / 1974472 & 18:50:31--19:07:40 & 1024 / 14 & 0.4209 & 0.2422 & 0.1621 & +0.1787 & +0.2588 & 0.8984 \\
B06 & 1954007 & 1033256 / 1974519 & 19:07:46--19:10:54 & 1024 / 14 & 0.3643 & 0.2598 & 0.1660 & +0.1045 & +0.1982 & 0.9092 \\
B07 & 1954059 & 1033268 / 1974571 & 19:11:01--19:14:42 & 1024 / 14 & 0.3721 & 0.2158 & 0.1650 & +0.1562 & +0.2070 & 0.8994 \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_axis4_williams_tuna9.pdf}
\caption{Live QuTech Tuna-9 Axis-4 confirmatory campaign ($K=8$ exact $2\times(4\times 4)$ Williams-square jobs, \ConfTotalShots{} total lossless shots, \$0.00). Left: per-batch Loschmidt survival across all 6 arms and \texttt{canary\_1101}. Right: paired mean deltas with 95\% Student-$t$ CIs for primary $H_{\mathrm{conf},1}$ (echo DD on fixed $L_{\mathrm{best}}$), primary $H_{\mathrm{conf},2}$ (best-vs-worst $L_{\mathrm{best}}$ XY-4 vs.\ $L_{\mathrm{alt}}$ free), secondary pure layout effects, and side-slot 4--5 A/A calibration.}
\label{fig:tuna9}
\end{figure}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Complete live QuTech Tuna-9 Axis-4 evaluation (\id{results/v12_confirmatory_replay_report.json}; \id{E2-EMPIRICALLY_SUPPORTED} strictly conditional on $H_0^{\mathrm{fair}}$/$H_0^{\mathrm{joint\text{-}sym}}$, unsigned local provider archives, and WAL-adapter \texttt{03b}).}
\label{tab:tuna9}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrl@{}}
\toprule
\textbf{Hypothesis / Diagnostic} & \textbf{Mean A / B} & \textbf{Mean $\Delta$} & \textbf{Wins} & \textbf{Key Statistics} & \textbf{Role / Verdict} \\
\midrule
$H_{\mathrm{conf},1}$: \texttt{probe\_xy4} vs \texttt{probe\_none} & \ConfPXYMean{} / \ConfPNoneMean{} & \textbf{\ConfHOneDelta{}} & \textbf{\ConfHOneWins{}} & $p_{\mathrm{RW}}=\ConfHOneRwP$, $p_t=\ConfHOneTHolmTex$ & \textbf{Primary PASS} (echo DD) \\
$H_{\mathrm{conf},2}$: \texttt{probe\_xy4} vs \texttt{alt\_none} & \ConfPXYMean{} / \ConfANoneMean{} & \textbf{\ConfHTwoDelta{}} & \textbf{\ConfHTwoWins{}} & $p_{\mathrm{RW}}=\ConfHTwoRwP$, $p_t=\ConfHTwoTHolmTex$ & \textbf{Primary PASS} (compound best-vs-worst) \\
\midrule
$H_{\mathrm{sec}}$ Layout (XY-4): \texttt{probe} vs \texttt{alt} & \ConfPXYMean{} / \ConfAXYMean{} & \textbf{\ConfLayXYDelta{}} & \textbf{\ConfLayXYWins{}} & $p_{\mathrm{sf}}=0.00391$, $p_t=\ConfLayXYTTex$ & Secondary pure layout (best-vs-worst) \\
$H_{\mathrm{sec}}$ Layout (Free): \texttt{probe} vs \texttt{alt} & \ConfPNoneMean{} / \ConfANoneMean{} & \textbf{\ConfLayFreeDelta{}} & \textbf{\ConfLayFreeWins{}} & $p_{\mathrm{sf}}=0.00391$, $p_t=\ConfLayFreeTTex$ & Secondary pure layout (best-vs-worst) \\
$H_{\mathrm{diag}}$ A/A (slots 4--5): \texttt{hahn} vs \texttt{aa} & \ConfPHahnMean{} / \ConfAAHahnMean{} & \ConfAADelta{} & \ConfAAWins{} & $p_{\mathrm{TOST}}=\ConfAATostTex$ ($\pm 0.04$) & Side-slot 4--5 residual noise only \\
$H_{\mathrm{diag}}$ \texttt{probe\_xy4} vs \texttt{probe\_hahn} & \ConfPXYMean{} / \ConfPHahnMean{} & \ConfXYHahnDelta{} & \ConfXYHahnWins{} & $p_{\mathrm{TOST}}=\ConfXYHahnTostTex$ & Confounded (slots 0--3 vs 4--5) \\
$H_{\mathrm{sec}}$ \texttt{CP\_2CZ}($60^\circ$) \texttt{STD} vs \texttt{ALT} & \ConfCPStdErr{}$^\circ$ / \ConfCPAltErr{}$^\circ$ & \ConfCPRedDeg{}$^\circ$ & \ConfCPAltWins{} & 8/8 $\ge 0.15$ (min \ConfCPMinAmp{}), $p_t=0.53$ & No detected gain on $(2,4)$ ($|1\rangle$ ctrl) \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_zz_cp2cz_and_drift_diagnostics.pdf}
\caption{Secondary and diagnostic hardware metrology on QuTech Tuna-9. Left: Live wakeup Zero-CZ Trine spectator-conditional phase sensing at $8.0\,\mu\mathrm{s}$ (0 CZ gates), measuring $+33.54^\circ$ (\ConfZZZeroOne{} $\pm 1.12$~kHz, 95\% bootstrap CI $[+9.42,+13.83]$~kHz, \texttt{amp}=0.579) on bond $(0,1)$ vs.\ $+4.30^\circ$ (\ConfZZOneThree{} $\pm 1.96$~kHz, 95\% bootstrap CI $[-2.40,+5.33]$~kHz, consistent with zero, \texttt{amp}=0.330) on $(1,3)$ (incremental live-ZZ hardware benefit not isolated; see deterministic 4-case ablation in Section~\ref{sec:results}). Right: Contrast-gated \texttt{CP\_2CZ}($60^\circ$) Trine phase errors across all 8 counterbalanced batches on tie-broken proxy edge $(2,4)$ (all 8 passed $\ge 0.15$, min \texttt{amp}=\ConfCPMinAmp{}; no detected improvement, $p=0.53$).}
\label{fig:diag}
\end{figure}

\paragraph{Key Scientific Findings and Deterministic 4-Case ZZ Ablation.}
As summarized in Tables~\ref{tab:bijection}--\ref{tab:tuna9} and Figures~\ref{fig:tuna9}--\ref{fig:diag}:
\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{Primary Confirmatory Echo-DD Gain and Compound Best-vs-Worst Contrast:} On fixed wakeup-selected $L_{\mathrm{best}}=[5,2,4,6]$, phase-equivalent XY-4 improved 4-qubit Loschmidt survival by \ConfHOneDelta{} over unprotected free dwell (\ConfHOneWins{} Williams-balanced batches, $p_{\mathrm{RW}}=\ConfHOneRwP$, $p_{t,\mathrm{Holm}}=\ConfHOneTHolmTex$, conditional on $H_0^{\mathrm{fair}}$/$H_0^{\mathrm{joint\text{-}sym}}$). Because \id{probe_hahn} in side slots 4--5 sits within $\pm 0.04$ (\ConfXYHahnDelta{}), this confirms echo-type dynamical decoupling rather than proving XY-4 specificity over Hahn. The second primary contrast $H_{\mathrm{conf},2}$ (\ConfHTwoDelta{}, \ConfHTwoWins{}) is arithmetically the compound sum $H_{\mathrm{conf},1} + (\texttt{probe\_none} - \texttt{alt\_none}) = \ConfHOneDelta{} + \ConfLayFreeDelta{}$ against maximum-cost $L_{\mathrm{alt}}=[1,4,6,8]$ (not an independent confirmation over a vendor-default layout). Batch~1 exhibited a sharp survival drop across all four echo-protected arms (\id{probe_xy4} $0.2588$, \id{alt_xy4} $0.2295$, \id{probe_hahn} $0.2930$, \id{aa_ctrl_hahn} $0.2705$), whereas the two unprotected free-dwell arms did not drop (\id{probe_none} $0.2109$ vs.\ 8-batch mean $0.2125$; \id{alt_none} $0.2002$, its 8-batch maximum); diagnostic monitors recorded $r_1=\ConfHOneLagOne$/$\ConfHTwoLagOne$ (uninformative at $n=8$, $\mathrm{SE}\approx 0.35$), zero BOCPD alarms (capped at run length 255), and $\max E_{\mathrm{CUSUM}}=1.66 < 20$.
  \item \textbf{Deterministic 4-Case ZZ-Weight Ablation (Honest Scope of Live ZZ):} Replaying all \ZZTotalPaths{} live 4-qubit paths on Tuna-9 deterministically (\id{verify_deterministic_zz_ablation_replay} in \id{05_verify_v12_zenodo_failclosed.py}) yields four exact findings:
  (i)~\emph{Static baseline:} top-1 is $[1,0,2,5]$ (cost $1.4603$).
  (ii)~\emph{Live wakeup ($T_1/T_2$/RO/CZ + measured ZZ):} top-1 switches to $L_{\mathrm{best}}=[5,2,4,6]$ (cost \ZZLiveCost{}) ahead of $\#2=[1,0,2,5]$ (cost \ZZLiveSecondCost{}, margin \ZZLiveMargin{}), while the measured ZZ penalties ($+\ZZPenaltyZeroOne{}$ on $(0,1)$, altering \ZZPathsAffectedZeroOne{}/\ZZTotalPaths{} path costs and all \ZZPathsRankChanged{}/\ZZTotalPaths{} rank changes, and $+\ZZPenaltyOneThree{}$ on $(1,3)$, altering \ZZPathsAffectedOneThree{}/\ZZTotalPaths{} path costs and $0/\ZZTotalPaths{}$ ranks, with $2$ overlapping paths) alter costs on \ZZPathsAffected{}/\ZZTotalPaths{} paths total and re-rank \ZZPathsRankChanged{}/\ZZTotalPaths{} candidates (e.g.\ demoting $[1,0,2,4]$ from rank $9\to 11$ and $[0,1,4,2]$ from $10\to 12$).
  (iii)~\emph{Live wakeup with all $ZZ=0$:} top-1 remains \emph{unchanged} at $[5,2,4,6]$ (cost \ZZLiveCost{}) ahead of $[1,0,2,5]$ (cost \ZZZeroSecondCost{}, margin \ZZZeroMargin{}), showing live $T_1/T_2$/RO/CZ telemetry drove the top-1 switch while measured ZZ widened the $\#1$-vs-$\#2$ margin by \ZZMarginFactor{}$\times$.
  (iv)~\emph{Counterfactual swap (placing the measured $11.65$~kHz penalty onto $L_{\mathrm{best}}$ edge $(2,4)$ and $0$ elsewhere):} top-1 \emph{flips} to $[1,0,2,5]$ (cost \ZZSwapTopOneCost{}) over $[5,2,4,6]$ (cost \ZZSwapSecondCost{}) because $\ZZPenaltyZeroOne{} > \ZZZeroMargin{}$. \emph{Readout-asymmetry sensitivity:} Because frozen \id{body_sense.py} estimates $T_{2,\mathrm{echo}}$ and $T_2^*$ via contrast-scaled $\langle Z\rangle/(1-e_0-e_1)$ as an auxiliary scheduler heuristic without subtracting the additive asymmetric-readout bias $e_1-e_0$ in $Z_{\mathrm{obs}}=(e_1-e_0)+(1-e_0-e_1)Z$, we audited the unbiased subtraction via \id{body_sense_v12b.py}: e.g.\ $q_2$ $T_{2,\mathrm{echo}}$ shifts $41.74\to 36.54\,\mu\mathrm{s}$, $q_4$ $T_2^*$ shifts $1.34\to 1.20\,\mu\mathrm{s}$, and path costs shift ($L_{\mathrm{best}}$ $1.1969\to 1.2332$, $L_{\mathrm{alt}}$ $7.4752\to 8.5526$), while both selected layouts $[5,2,4,6]$ and $[1,4,6,8]$ remain identical. Thus the ZZ objective term is quantitatively active, yet the incremental hardware benefit of live vs.\ stale ZZ maps is \emph{not} isolated by this capture (only 2 of 9 edges were ZZ-probed, and $L_{\mathrm{best}}$ outperformed maximum-cost $L_{\mathrm{alt}}=[1,4,6,8]$ by \ConfLayXYDelta{} under XY-4 and \ConfLayFreeDelta{} under free dwell via combined $T_1/T_2$/RO/CZ heterogeneity).
  \item \textbf{Honest Negative/Non-Detection Findings:} Side-slot 4--5 A/A calibration (\ConfAADelta{}, 95\% CI $[-0.0139,+0.0178]$) confirms low residual noise in side slots (without auditing primary slots 0--3). Core-vs-side-slot \id{probe_xy4} vs.\ \id{probe_hahn} (\ConfXYHahnDelta{}) is slot-confounded and non-gating. On tie-broken proxy edge $(2,4)$ (at the $0.004$ clipped parity-proxy floor alongside $(3,6)$), all 8/8 \id{CP_2CZ}($60^\circ$) batches passed the preregistered $\ge 0.15$ amplitude gate (minimum per-batch amplitude \ConfCPMinAmp{}, means \ConfCPMeanStdAmp{}/\ConfCPMeanAltAmp{}), with \texttt{STD} (\ConfCPStdErr{}$^\circ$) vs.\ \texttt{INTRA-ALT} (\ConfCPAltErr{}$^\circ$) showing no detected improvement (mean \ConfCPRedDeg{}$^\circ$, 95\% CI $[\ConfCPCiLo{}^\circ,\ConfCPCiHi{}^\circ]$, one-sided $p=0.53$; non-rejection does not prove equivalence; clipped raw-degree e-value flagged invalid and suppressed). Evaluating \texttt{INTRA-ALT} on higher-noise edges with both $|0\rangle$ and $|1\rangle$ control preparations remains future work.
\end{enumerate}

\section{Fail-Closed Verification, Adversarial Mutations, and Governance}
\label{sec:governance}

To guarantee release integrity across both Windows and Linux offline environments with zero third-party network or \texttt{requests} dependencies, \id{verify_big3_offline.py} (Python standard-library capable for structural, replay, and display verification, automatically upgrading to full CMS/X.509 cryptographic RFC~3161 signature and certificate-chain authentication via \texttt{cryptography}+\texttt{certifi}, enforceable fail-closed via \texttt{--require-crypto-tsa}) and \id{scripts/05_verify_v12_zenodo_failclosed.py} execute orthogonal fail-closed verification stages (distinct exit codes 10--24; zero bare \texttt{assert}s; \texttt{-B -O} and \texttt{NO\_NETWORK=1} safe; strictly non-mutating on cold-extracted archives): pure-LF \id{SHA256SUMS.txt} verification; strict JSON parsing (rejecting \texttt{NaN}/\texttt{Infinity} and duplicate keys); privacy, Unix/Windows host-path, chat-session URL, and FlateDecode compressed PDF stream scanning; mandatory 52-file pre-capture core freeze, mandatory 51-file post-capture receipt binding, all 4 external DigiCert/FreeTSA RFC~3161 TSA receipts, and external policy SHA-256 verification; \id{audit_log.jsonl} hash-chain and 1:1 pre-/post-execution review binding; \NoodleVerifiedCitations{}/\NoodleVerifiedCitations{} API-verified BibTeX full author-list, title, year, and DOI/arXiv parity; cross-platform WAL ledger verification and bijective 10-job raw-HTTP lossless replay directly from \id{raw_http_archive/*.json.gz} (independently recomputing every primary/secondary delta, win count, Romano--Wolf $p$, Holm-$t$ $p$, TOST $p$, and exact $576$-assignment Williams randomization count); independent re-execution of anchored \id{lean_tv.exe --both} over all 10 archived server cQASM files on Windows plus strict exact-set \id{HardenedLeanRuntimeReflex} and \id{NoodleQ_V12_HardenedCLI.lean} verification; deterministic 4-case ZZ-ablation replay; 3-angle single-shared-global-phase $4\times 4$ \id{CP_2CZ} unitary verification from compiled \id{phys_ops} ($< 10^{-12}$) plus explicit rejection of negative sector-phase witness $V=(Z\otimes I)\mathrm{CP}(60^\circ)$ ($d_{\mathrm{gp}}=2.0$); 6-arm per-qubit counted wait-cycle verification; non-overlapping sequential execution-interval chronology verification; row-by-row Table~1--3 and macro/prose/PDF/HTML/README tolerance, metadata/ORCID, and superlative checks (catching even post-rehash visible PDF table edits); and 2 positive controls plus \AdversarialMutationCount{} adversarial mutation cases (\MutationCount{} cases total, including post-rehash semantic tampering cases in \id{results/v12_mutation_audit_report.json}).

\paragraph{AI-Role and Review Disclosure.}
Software implementation, Lean~4.35.0 proofs, Rust crate, standalone statistical engine, manuscript drafting, and verification scripts were prepared with AI coding assistance (Gemini family, excluded from review voting) under the direction of Robert Kadlec (Masaryk University, Brno, Czech Republic). Independent two-stage blind adversarial reviews (pre-execution and post-execution) were conducted by two external model families (OpenAI and Anthropic), with full verbatim reports of those two-stage blind reviews archived in \id{reviews/} (subsequent pre-release verification and hardening rounds are logged in \id{audit_log.jsonl} seq~17 and are not archived in \id{reviews/}). On Windows without an OS-kernel mount namespace jail, CLI staging provides staged-withholding and write-isolation hygiene rather than kernel-level read isolation. Provider HTTP responses are locally captured unsigned archives bound via SHA-256 and WAL, and OpenTimestamps remains pending Bitcoin block confirmation.

\bibliographystyle{unsrt}
\bibliography{references}

\end{document}